\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{pdfauthor={Kunal Tyagi},colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Storing data before choosing the network},
pdfsubject={Uniform compression of residual attention values and gradients}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\E}{\mathbb E}

\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\nm}[1]{\lVert #1\rVert}

\newcommand{\eps}{\varepsilon}

\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}

\newcommand{\sign}{\operatorname{sign}}

\newcommand{\B}{\mathbb B}

\newcommand{\HH}{\mathcal H}
\newcommand{\row}{\mathrm{row}}
\newcommand{\en}{\mathrm{ent}}
\newcommand{\ud}{\mathrm{d}}

\newcommand{\ang}[1]{\langle #1\rangle}
\begin{document}
\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Storing data before choosing the network\par}
\vspace{.48em}
{\large Uniform compression of residual attention values and gradients\par}
\vspace{.55em}
{\normalsize Kunal Tyagi\par}
{\small\href{mailto:hello.jay.tyagi@gmail.com}{\textnormal{hello.jay.tyagi@gmail.com}}\par}
\vspace{.22em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
Can an encoder forget a data set before knowing which interacting model will use it? We give a deterministic mergeable summary of $t$ observations in the unit $\ell_r$ ball of $\R^d$. After encoding, one may choose the width, number of residual steps, attention matrices and readout of a permutation-invariant network. The summary preserves its scalar objective and first parameter differential uniformly over this entire family. We bound input projections in $\ell_s$, internal row sums, total absolute score coefficients and total residual time. For $\alpha=1/r+1/s-1>0$ the cost is $O(\eps^{-1/\alpha}\log(2dt/\eps))$ retained bits. At high dimension and polynomial sample size, a single linear average already forces the same order. In one input dimension, growing width and duration allow values alone to require $\exp(\Omega(T))$ bits at fixed error. Tilting the averaging law gives a double exponential upper bound in a polynomial of the duration $T$ for the common substitute. The proof constructs a common substitute empirical law using local Taylor expansions at sparse anchors. Distributing the multiplicity of a symmetric tensor entry between its stored and tested factors allows convergence even when a global Taylor series diverges. One can compute a surrogate objective and its gradient directly on the message with polynomially many exact arithmetic operations, without reconstructing observations. A polynomial bit simulation exists for rational queries with supplied precision tables. Constants can be large and fixed machine precision can fail.
\end{abstract}

\section{Which decisions have to precede storage?}

A training procedure usually retains examples or a representation tailored to a chosen model. Consider changing the order of the decisions. A stream is read once and discarded. Only then does an analyst choose how the observations will interact, how often those interactions will be repeated, and in which parameter directions to differentiate the result. Can one short message serve every such analyst?

The distinction from a single prediction is substantial. In an attention network each observation helps generate the next representation of every other observation. Altering the input law changes the keys and values in the next layer, the denominator of each subsequent read and the derivatives of all of them. Matching the outputs of a first layer on a sample of queries gives no immediate rule for the next layer.

Under explicit geometric and dynamical restrictions, in high dimension at polynomial sample size, answering all these questions simultaneously costs only the order of preserving the linear means. The positive result uses a common substitute data set. Every later model can be run on that same substitute, and each gradient is a gradient of the corresponding substitute objective. A second decoder operates on the stored coefficients directly. We also exhibit the resource that a one-dimensional repeated computation can spend to destroy this conclusion.

\smallhead{Scope.}
The inputs form a multiset. We study empirical objectives, with no population generalization claim. The bit count concerns persistent information between receiving the observations and choosing the model. Finding a compatible substitute law can be expensive. Section~\ref{s:direct} shows how to avoid this search by using derivatives in place of observations. A practical speedup would also require favorable constants and numerical conditioning.

\section{The model}

Write $X=\B_r^d$, where $\B_r^d$ is the closed unit ball for $1\le r\le\infty$. Let $\mu$ be the empirical probability measure of $t\ge1$ observations in $X$. Write $s'$ for the dual exponent of $s\in[1,\infty]$ and set
\[
        \alpha=1/r-1/s'=1/r+1/s-1 .
\]
We use the following matrix norms, with the corresponding absolute-sum convention for a single row,
\[
 \nm{A}_{\row,s}=\max_i\nm{A_{i,:}}_s,\qquad
 \nm{P}_{\en}=\sum_{ij}|P_{ij}|.
\]

Choose any finite width $m$ and any finite number $L$ of steps, including zero. For an arbitrary law $\lambda$ on $X$ the field $z_j^\lambda(x)\in\R^m$ starts at $Ax+b$. At each step write $z=z_j^\lambda$ and suppress the layer index on parameters. Define
\begin{align}
 S(x,y)&=z(x)^\T P z(y),\qquad
 Z(x)=\int e^{S(x,y)}\,\ud\lambda(y),\nonumber\\
 V(x)&=\int e^{S(x,y)}D z(y)\,\ud\lambda(y),\qquad
 H(x)=V(x)/Z(x),\label{eq:heads}\\
 z_{j+1}^\lambda(x)&=z(x)+h_j\tanh\!\left(B z(x)+C H(x)+b_j\right).\label{eq:step}
\end{align}
The nonlinearity acts coordinatewise. This is unmasked self-attention with a learned bilinear score, local mixing and a residual update. The scalar objective is
\begin{equation}\label{eq:objective}
              J_\lambda(\theta)=\int a^\T z_L^\lambda(x)\,\ud\lambda(x).
\end{equation}
Below we also allow a squared loss. The notation $\theta$ includes the initial parameters, the parameters of all the layers and the readout.

Fix constants $B_*\ge1$ and $T\ge0$. The constraints are
\begin{align}
 &\nm{A}_{\row,s},\ \nm{b}_\infty,\ \nm a_1\le B_*,
 \qquad h_j\ge0,\quad \sum_{j=0}^{L-1}h_j\le T,\label{eq:initial}\\
 &\nm B_{\row,1},\ \nm C_{\row,1},\ \nm D_{\row,1},\
 \nm P_{\en},\ \nm{b_j}_\infty\le B_*
 \quad\text{at every step}.\label{eq:params}
\end{align}
The sum of absolute entries in a score matrix bounds its action on a pair of $\ell_\infty$ balls independently of width. It is a substantive restriction. Bounding every entry by one would allow the score budget to grow with $m$. The duration $T$ controls the total possible motion of each hidden coordinate. A network may divide the same budget among arbitrarily many updates.

The norm $\nm{\xi}_*$ on parameter directions is the maximum of the block norms in \eqref{eq:initial}--\eqref{eq:params}, excluding step sizes, which are held fixed. Write $\dot J_\lambda=\ud J_\lambda(\theta)[\xi]$. Perturbations are ordinary ambient derivatives, including at a constraint boundary. If parameters are tied, choose identical perturbations at all occurrences. This convention tests simultaneous changes to many entries, including a shared weight at every step.

\begin{theorem}[One message for all subsequent models]\label{t:all}
Fix $r,s,B_*,T$. If $\alpha>0$ and $0<\eps\le1/2$, a deterministic summary of any $t$ observations uses
\begin{equation}\label{eq:bits}
             O_{r,s,B_*,T}\!\left(\eps^{-1/\alpha}\log(2dt/\eps)\right)
             \quad\text{bits}.
\end{equation}
Two summaries can be combined without the data, and the guarantee holds at every node of every binary merge tree. From the summary one can select a single empirical law $\nu$ on $X$ with $t$ atoms counted with repetitions, independent of subsequent model choices, such that
\[
 \sup_{\theta,L,m,(h_j)}
 \max\left\{|J_\mu-J_\nu|,\ 
       \sup_{\nm{\xi}_*\le1}|\dot J_\mu-\dot J_\nu|\right\}\le\eps .
\]
The supremum uses \eqref{eq:initial}--\eqref{eq:params}. The substitute observations need not be original rows. No access to the original stream is needed after encoding.
\end{theorem}

\begin{theorem}[Two limits]\label{t:no}
For sufficiently small $\eps$, if $\alpha>0$ and $d\ge\eps^{-2/\alpha}$, any such message needs $\Omega_{r,s}(\eps^{-1/\alpha}\log d)$ bits. If $\alpha\le0$, it needs $\Omega(d)$ bits at fixed small error. Both claims require only output values of width-one linear models. Even when $\alpha>0$, allowing $T$ of order $\log(2d)$ can force $\Omega(d)$ bits for a width-one tied update with $B_*=1$. These lower bounds apply to arbitrary encoders and decoders with simultaneous success probability at least $2/3$ per input.
\end{theorem}

At $r=s=1$ the leading accuracy cost is $1/\eps$. At $r=2,s=1$ it is $1/\eps^2$. The usual Euclidean pair $r=s=2$ is on the linear obstruction boundary. The high-dimensional match is for $t$ polynomial in $d$. We make no sharp claim about large $T$, other hidden constants or smaller dimensions.

\section{Prior work and the point of departure}

\smallhead{Data compression for later learning.}
PASS-GLM \cite{pass} uses polynomial approximate sufficient statistics for generalized linear models. Chhaya et al.\ \cite{chhaya} study streaming coresets for symmetric moment tensors. CRAIG \cite{craig} uses subsets for gradient-based training, and Tukan et al.\ \cite{tukan} explicitly seek one model-independent coreset using radial basis approximation. These results preclude a broad claim of being first to retain statistics before choosing a model or first to approximate gradients. We study an interacting empirical law. The individual summand in \eqref{eq:objective} itself depends on all the observations, and each subsequent residual step recomputes the interactions. We count retained bits for a common representation across architectures in a bounded family. Our decoder gives no efficient subset selection algorithm.

\smallhead{Interacting observations.}
Deep Sets \cite{sets} studies permutation-invariant learning. Kawata and Suzuki \cite{kawata} treat attention as an operator on measures. Furuya et al.\ \cite{furuya} study Lipschitz transformer approximation. The distinction between a number of residual steps and an elapsed time is familiar from residual networks and differential equations \cite{sander}. The effects of depth and sensitivity on transformer computations have also received considerable study \cite{hahn,sanford}. Here the quantity to preserve is an entire collection of empirical values and differentials at a given input, including queries chosen after the state has been seen.

\smallhead{What a single read misses.}
Attention coresets \cite{liberty} address many queries on a given collection of keys and values. A companion manuscript \cite{first} uses sparse tensor coordinates and a dual-norm packing for a single content read with sparse inhibitory tags. Its factorially decreasing exponential coefficients pay for all tensor degrees. That argument encounters a genuine problem with the reciprocal in the next layer. For example the scalar response $\tanh(Rx)$ from two opposite keys has complex poles at distance $\pi/(2R)$ from zero. For $R>\pi/2$ its Taylor series at zero cannot serve the real interval $[-1,1]$. Even a local expansion with coefficients of size $\rho^{-\ell}$ for $\rho<1$ can be too expensive if every order of the data still has unit norm.

\smallhead{Our approach.}
We use the classical ideas of anchored mixed differences, symmetric powers \cite{sym} and mergeable frequent-item estimates \cite{merge,kutz}. The central step is to split a tensor orbit's multiplicity between the stored vector and its test. After removing a sparse anchor, the stored norm then decreases geometrically at a rate we can set in advance. This permits analytic functions with arbitrarily small fixed local radii. The next step shows why the functions needed for all later network evaluations retain such a common radius even as the number of steps grows. The bounds are self-contained.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
box/.style={draw=pine,rounded corners=2pt,fill=pine!3,align=center,minimum height=1cm,text width=4.9cm}]
\node[box] (a) at (0,2.9) {Round inputs and expand\\at sparse anchors};
\node[box] (b) at (6.5,2.9) {Bound spatial derivatives\\of states and tangents};
\node[box] (c) at (0,1.35) {Merge signed means\\of symmetric words};
\node[box] (d) at (6.5,1.35) {Control every layer integral\\in one common test class};
\node[box,draw=navy,fill=navy!3] (e) at (0,-.3) {Choose a compatible law\\and compare trajectories};
\node[box,draw=navy,fill=navy!3] (f) at (6.5,-.3) {Alternatively, propagate\\a signed rule directly};
\draw[->,thick,graytext](a)--(c);\draw[->,thick,graytext](b)--(d);
\draw[->,thick,graytext](c)--(e);\draw[->,thick,graytext](d)--(f);
\draw[->,graytext](c.south east)--(f.north west);
\draw[->,graytext](d.south west)--(e.north east);
\end{tikzpicture}
\caption{The summary is independent of the future network. The two decoders use the same test estimates, with different positivity and numerical requirements.}
\end{figure}
\section{A class of empirical tests}\label{s:test}

For a real scalar function $f$ smooth on a neighborhood of $X$, and an ordered word $I=(i_1,\ldots,i_\ell)\in[d]^\ell$, set $\partial_I=\partial_{i_1}\cdots\partial_{i_\ell}$. Write
\[
 A_\ell(f)=\frac1{\ell!}\left\|\left(\sup_{x\in X}|\partial_I f(x)|\right)_{I\in[d]^\ell}\right\|_s,\qquad
 A_0(f)=\sup_{x\in X}|f(x)|.
\]
The supremum is inside the norm. This matters when different derivative entries will be evaluated at different anchors. Let $\HH(M,\rho)$ consist of $f$ with $A_\ell(f)\le M\rho^{-\ell}$ for all $\ell\ge0$. We may take $M\ge1$ and $0<\rho\le1$.

\begin{theorem}[Simultaneous analytic tests]\label{t:analytic}
Suppose $\alpha>0$ and $M,\rho$ are fixed. A deterministic mergeable summary using
$O_{r,s,M,\rho}(\tau^{-1/\alpha}\log(2dt/\tau))$ bits for $0<\tau\le1/2$ determines a common empirical law $\nu$ with
\[
        \sup_{f\in\HH(M,\rho)}
         \left|\int f\,\ud\mu-\int f\,\ud\nu\right|\le\tau .
\]
The construction uses only a finite grid of possible substitute observations.
\end{theorem}

\begin{remark}
The condition controls all orders of mixed derivatives in a dimension-sensitive norm. Ordinary real analyticity on a fixed finite-dimensional compact set allows bounds with constants depending on dimension. Such a statement would be insufficient here.
\end{remark}

\subsection{Move the center without storing it for every row}

We first give a factorization independent of the incoming measure. Throughout, a dyadic step means an integer power of two. Fix a dyadic step $\eta\in(0,1)$ so small that
\[
        (2\eta^r)^\alpha\le \rho/16 .
\]
For each $x\in X$ let $a$ be the result of rounding each coordinate toward zero to a multiple of $\eta$. Put $y=x-a$. Then
\[
 \nm a_r,\nm y_r\le1,\quad
 \nm y_\infty\le\eta,\quad
 \nm y_{s'}\le\eta^{1-r/s'}=\eta^{r\alpha}.
\]
The nonzero entries of $a$ form a set of named pairs $S=\{(i,a_i):a_i\ne0\}$ of size at most $P=\lfloor\eta^{-r}\rfloor$. An admissible set $E$ is any such grid support with at most one amplitude per name, whose vector $a_E$ lies in $X$. Include the empty support.

Taylor expansion at $a$ gives
\[
 f(x)=\sum_{\ell\ge0}\sum_{I\in[d]^\ell}
       \frac{\partial_I f(a)}{\ell!}\, y_I,\qquad
       y_I=\prod_{i\in I}y_i ,
\]
where a repeated index contributes each time. For the remainder after degree $\ell-1$, the one-variable Taylor theorem on the segment from $a$ to $x$ gives a bound $A_\ell(f)\nm y_{s'}^\ell$. This tends to zero, and the same majorant gives absolute convergence.

Use subset inversion to write $\partial_I f(a)/\ell!=\sum_{E\subseteq S}c_{E,I}$, with
\[
 c_{E,I}=\frac1{\ell!}\sum_{F\subseteq E}(-1)^{|E|-|F|}\partial_I f(a_F).
\]
The array contains all admissible $E$, regardless of the particular row. It has a dimension-independent bound
\begin{equation}\label{eq:coeff}
      \nm{(c_{E,I})_{E,I}}_s\le C_0(2/\rho)^\ell .
\end{equation}
Indeed for $|E|=j$ take the $j$ named coordinates in increasing order. The mixed difference is the signed integral of the derivative in those coordinates of $\partial_I f/\ell!$ over their rectangle from zero to the named amplitudes. The rectangle is inside $X$ and its volume is at most
$\prod_{i\in E}|a_i|\le j^{-j/r}$ by the arithmetic-geometric
mean inequality on the $r$th powers. Use volume one at $j=0$. Each increasing index list has at most $(2/\eta)^j$ amplitude assignments. Hence for that $j$ the norm is at most
\[
 (2/\eta)^{j/s}j^{-j/r}\frac{(\ell+j)!}{\ell!}A_{\ell+j}(f)
 \le M(2/\eta)^{j/s} j!j^{-j/r}(2/\rho)^{\ell+j}.
\]
For $r=1$ the factor $j!j^{-j}$ is at most one.
Sum over $0\le j\le P$. This proves \eqref{eq:coeff} even though the number of possible anchors grows with $d$. Merely keeping a separate summary for each possible anchor would lose this property.

\subsection{Which side pays for permutations?}\label{s:orbit}

The ordered tensor $y^{\otimes\ell}$ has $\ell_r$ norm $\nm y_r^\ell$, which can equal one even for small $\eta$. For instance a vector can have many tiny coordinates. Using \eqref{eq:coeff} directly on these ordered data gives a growing accuracy cost.

Retain only nondecreasing words $I$ of length $\ell$. Let $m_I$ be the number of ordered words obtained by permutation, and let $w_I$ be the smallest power of two at least $m_I^{1/s'}$. Form a stored and a tested array respectively,
\[
        u_{\ell,E,I}(x)=\ind\{E\subseteq S\}w_I y_I,\qquad
        b_{\ell,E,I}(f)=\frac{m_I}{w_I} c_{E,I}.
\]
Their pairing is exactly the $\ell$th Taylor contribution. By symmetry of the derivatives and $(m_I/w_I)^s\le m_I$, the bound \eqref{eq:coeff} applies to $b_\ell$ unchanged. For $\alpha>0$ both $r$ and $s$ are finite.

\begin{lemma}[Decay of the stored factor]\label{l:symm}
Uniformly on $X$,
\[
   \nm{u_\ell(x)}_r\le
   2^{1+P/r}\exp(\alpha\eta^{-r})\,(2\eta^r)^{\ell\alpha}.
\]
\end{lemma}
\begin{proof}
Let $p_I=|y_I|^r$. The multinomial identity gives $\sum_I m_I p_I=\nm y_r^{r\ell}\le1$, using the empty product for degree zero. The ordinary generating function without multiplicities yields
\[
 \sum_{I:\,|I|=\ell}p_I
 \le z^{-\ell}\prod_{i=1}^d(1-z|y_i|^r)^{-1}
 \le (2\eta^r)^\ell e^{\eta^{-r}},
 \qquad z=(2\eta^r)^{-1}.
\]
Indeed $z|y_i|^r\le1/2$ and $-\log(1-v)\le2v$ in this interval. Put $\gamma=r/s'$, so $1-\gamma=r\alpha$. By H\"older,
\[
 \sum_I m_I^\gamma p_I\le
  \left(\sum_I m_Ip_I\right)^\gamma
  \left(\sum_I p_I\right)^{1-\gamma}.
\]
For $\gamma=0$ use the second sum alone. There are at most $2^P$ copies for the subsets of $S$, and $w_I\le2m_I^{1/s'}$. Taking the $r$th root gives the result.
\end{proof}

Choose a dyadic $\omega$ between $(2\eta^r)^\alpha$ and $\rho/8$ and a fixed power of two $H$ at least the prefactor in Lemma~\ref{l:symm}. Divide $u_\ell$ by $H\omega^\ell$ and multiply $b_\ell$ by the same quantity. Calling the results $U_\ell(x),V_\ell(f)$, we have proved
\begin{equation}\label{eq:factor}
  f(x)=\sum_{\ell\ge0}\ang{V_\ell(f),U_\ell(x)},\qquad
  \nm{U_\ell(x)}_r\le1,\quad
  \nm{V_\ell(f)}_s\le C_1 4^{-\ell}.
\end{equation}
This is the step at which the strict inequality $r<s'$ becomes useful twice. It controls the residual distance to a real center and leaves a positive exponent on the generating function without multiplicities.

\subsection{A common finite substitute}

\begin{lemma}[A signed mean]\label{l:mg}
For vectors of unit $\ell_r$ norm or less and a dyadic $h\in(0,1]$, at most $J=\lceil h^{-r}\rceil$ signed counters suffice to estimate their empirical mean in $\ell_{s'}$ to error $(2h)^{r\alpha}$ through arbitrary binary merges. Counter magnitudes on $t$ observations take $O(\log(2t/h))$ bits each. For $h=1$ we may use zero.
\end{lemma}
\begin{proof}
Round each incoming coordinate to a multiple of $h$ toward zero. There are at most $h^{-r}$ nonzero coordinates per row and their absolute sum is at most $h^{1-r}$. Store signed sums. At a join add the dictionaries and reduce every magnitude toward zero by the $(J+1)$st largest absolute entry, stopping at zero and using zero decrement if no pruning is needed. The lattice is preserved.

If $c$ is the retained sum, then the coordinate error from pruning, relative to the sum of rounded inputs, is at most $(th^{1-r}-\nm c_1)/(J+1)$. Indeed the numerator is nonnegative at leaves, superadditive under addition by the triangle inequality, and increases by at least $J+1$ times the common decrement at pruning. Including input rounding gives error at most $2th$ in each coordinate. Every retained entry lies between the incoming negative and positive sums in that coordinate. Its distance to their sum is thus at most the incoming absolute sum in that coordinate. Minkowski gives $\ell_r$ error at most $t$. Interpolate, using $1-r/s'=r\alpha$, and divide by $t$. The counter magnitude is at most $t$, proving the bit bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t:analytic}]
Initially round each $x$ toward zero to a dyadic grid of step $g$ small enough that $Mg^{r\alpha}/\rho\le\tau/3$, and call the resulting empirical law $\tilde\mu$. By the first derivative bound and the same interpolation as for $y$, this costs at most $\tau/3$ per test. The grid makes the possible rows a finite alphabet.

For every degree choose the largest dyadic $h_\ell\le1$ with
\[
 C_1 4^{-\ell}(2h_\ell)^{r\alpha}\le
             (\tau/3)2^{-\ell-1}.
\]
If $h_\ell=1$ omit the level. Otherwise apply Lemma~\ref{l:mg} to $U_\ell$ with this grid. With the exact count $t$, the dictionaries and \eqref{eq:factor} determine an estimate of every test mean on $\tilde\mu$ to within $\tau/3$. These estimates are used in the proof only. The actual decoder can avoid evaluating any derivatives of the tests.

For included degrees the next larger grid fails the inequality, whence
\[
 J_\ell=O\!\left(\tau^{-1/\alpha}2^{-\ell/\alpha}\right),
 \qquad \log(1/h_\ell)=O(1+\log(1/\tau)).
\]
A coordinate is a subset of at most $P$ names with fixed-grid amplitudes and a sorted word of length $\ell$, costing $O((1+\ell)\log(2d))$ bits. Include occupancy bits in fixed slots, and the count in a self-delimiting code. The sum of $(1+\ell)J_\ell$ over the active levels is $O(\tau^{-1/\alpha})$. This proves the asserted bound, including the value precision. The constants describing the grids are common to all states.

Finally enumerate all histories of length $t$ on the finite grid in $X$ and all binary merge trees until the observed state is reproduced. A match exists, namely the rounded history and its own tree. Use any fixed rule to choose the first match. Call its law $\nu$. The same dictionaries estimate test means on $\nu$ to $\tau/3$, because initial rounding leaves grid points fixed. The triangle inequality yields the claim. All states can be computed with exact dyadic operations after the initial rounding, with the exponents and grid parameters fixed publicly. As usual for real parameters we assume the fixed ball membership comparisons are available.
\end{proof}

This decoder is a finite existence construction. The substitute may be as large as the original data and search may cost far more than a fresh fit. A merge of states does not require the search. Neither the original rows nor the reconstructed ones are part of the retained state.

\subsection{A positive substitute without matching a merge tree}

\smallhead{Convex constraints.}
Let $c_\ell/t$ be the retained mean at an active level and
$\delta_\ell=(2h_\ell)^{r\alpha}$. On the rounded alphabet it suffices
to find a probability law $\nu$ satisfying
\[
 \left\|\int U_\ell\,\ud\nu-c_\ell/t\right\|_{s'}\le\delta_\ell
 \qquad\text{at every active level}.
\]
The rounded empirical law is feasible. Any solution gives the
same test bound by \eqref{eq:factor}, including the zero estimates
at omitted levels. These are convex constraints on probabilities.
If multiplicities summing to $t$ are required, integrality is an
additional restriction.

\smallhead{A dimension-independent support bound with slack.}
Run the construction at tolerance $\tau/2$ and double the radii
in these constraints. A probability law on
$O_{r,s,M,\rho}(\tau^{-1/(1-1/b)})$ atoms then suffices for the
original tolerance, where $b=\min(2,s')>1$. This version allows
a different number of equally weighted atoms. To verify it, put
$a=\max(r,b)$, finite since $\alpha>0$. Each $U_\ell$ has
$\ell_a$ norm at most one and $a\le s'$. For $N$ independent
draws from the rounded empirical law the expected $\ell_{s'}$
error in their mean at any level is at most
$C_a N^{1/b-1}$. Indeed subtract an independent copy inside
the expectation by Jensen, swap each pair with a fair sign and
use the triangle inequality. For fixed vectors $v_i$ of
$\ell_a$ norm at most one and independent signs $\sigma_i$,
\[
 \E\left\|\sum_i\sigma_i v_i\right\|_a
 \le C_a\left(\sum_j\Big(\sum_i v_{ij}^2\Big)^{a/2}\right)^{1/a}
 \le C_a N^{1/b}.
\]
The first bound follows by integrating the scalar sub-Gaussian
tail, obtained by $\cosh x\le e^{x^2/2}$. For $a\le2$ use
subadditivity of the $a/2$ power, and for $a>2$ use Minkowski
in $\ell_{a/2}$. On active levels maximal dyadic choice gives
$\delta_\ell\ge c\tau 2^\ell$. The sum of expected errors
divided by these radii is below one for the indicated sample
size with a large constant. Some empirical law therefore
satisfies all doubled constraints. Doubling only the substitute
part of the three error allowances leaves the original
tolerance intact. This argument proves existence without
granting the decoder access to those independent draws.

\smallhead{A hard linear optimization subproblem.}
Even a linear objective in the feature coordinates can be hard
to optimize over individual candidate atoms. Take $r=2,s=1$
and the active level $\ell=4$. At $E=\varnothing$, all relevant
multiplicity weights are one since $s'=\infty$.
For an $n$-vertex graph replace each vertex by $m>\eta^{-2}$
clones, a fixed integer. Put $d=nm$ and
$t_i=\sum_{j\text{ cloning }i}y_j^2$ for the rounding residual.
The quartic
\[
              \sum_{\{i,k\}\text{ edge}} t_i t_k
\]
is linear in these level-four features after undoing their
common scale. Its maximum on the continuous ball is
$(1-1/\omega_G)/2$ for clique number $\omega_G$.
Indeed $\sum_i t_i\le1$. At fixed total mass transfer the
combined mass of any two nonadjacent vertices to the endpoint
with larger neighbor sum. This cannot decrease the objective.
On a clique use Cauchy--Schwarz. Equality on a largest clique
is attained by spreading squared mass equally over its clones,
so all coordinates are below $\eta$ and $y=x$. This is the
simplex argument of Motzkin and Straus \cite{ms}.

On the dyadic alphabet round this maximizer toward zero.
The objective loss is at most $2\sqrt d\,g$ by Cauchy--Schwarz
on the squared coordinate differences and the unit bound on
neighbor sums. Choose $g\le 1/(32 n^2\sqrt d)$ and keep level
four, possible with polynomially small $\tau$ at fixed test
parameters. The possible clique maxima are spaced by at least
$1/(2n^2)$. Thus even additive $1/(16n^2)$ optimization of this
scaled linear objective recovers the clique number. This proves
NP-hardness for a general linear optimization oracle \cite{karp}.
It does not prove hardness of finding a positive substitute from a
promised summary. The objective directions required for that task
could be more restricted.
\section{Uniform control of an interacting network}\label{s:flow}

We next show that the scalar functions integrated at every layer, including the ones used when differentiating, lie in a common class $\HH(M,\rho)$. Uniformity in the number of steps is essential. Repeated application of an ordinary analytic composition estimate could shrink the available radius at every step.

\subsection{Real values and tangent equations}

Throughout let $C_*$ denote positive constants that may change from line to line and depend on $B_*,T$ only. Use the maximum absolute coordinate for vector fields, including a supremum over the argument. Since $\nm{x}_{s'}\le1$, the primal fields satisfy
\[
 \nm{z_j^\lambda}_\infty\le 2B_*+T=:Q,\qquad
 |S|\le B_*Q^2=:R_*,\qquad Z\ge e^{-R_*}.
\]
These estimates hold for any probability law $\lambda$ on $X$ and any query point in $X$. The attention average is a convex combination with $\nm H_\infty\le B_*Q$.

Fix a direction $\xi$ of norm at most one. The tangent field $w=\dot z$ starts at $\dot A x+\dot b$. At a given layer, with $G(x)=Bz(x)+CH(x)+b_j$, its equations are
\begin{align}
 \dot S(x,y)&=w(x)^\T Pz(y)+z(x)^\T \dot Pz(y)+z(x)^\T Pw(y),\nonumber\\
 \dot Z(x)&=\int e^S \dot S\,\ud\lambda(y),\nonumber\\
 \dot V(x)&=\int e^S\bigl(\dot S Dz(y)+\dot D z(y)+Dw(y)\bigr)\,\ud\lambda(y),\label{eq:tangent}\\
 \dot H(x)&=(\dot V(x)-H(x)\dot Z(x))/Z(x),\nonumber\\
 w^+(x)&=w(x)+h_j(1-\tanh^2G(x))\odot
       (\dot Bz(x)+Bw(x)+\dot C H(x)+C\dot H(x)+\dot b_j).\nonumber
\end{align}
Here $\odot$ means coordinatewise multiplication. For empirical laws this is differentiation of finite sums. The equations imply
\[
 1+\nm{w^+}_\infty\le(1+C_*h_j)(1+\nm w_\infty).
\]
Indeed $\dot S$ is bounded by $Q^2+2B_*Q\nm{w}_\infty$, and the remaining terms are affine in the tangent variables with bounded coefficients and denominators bounded away from zero. Hence $1+\nm{w_j}_\infty\le3\exp(C_*T)$ uniformly. The estimates use row sums and the entrywise score norm, so no hidden width or depth factor enters here.

\subsection{Spatial derivatives with a common radius}

For $u>0$ write $N_u(f)=\sum_{\ell\ge1} u^\ell A_\ell(f)$. For vector fields use the maximum of this quantity over coordinates. For a family of scalar entries, a real bound means a uniform bound on $A_0$.

\begin{lemma}[Local calculus]\label{l:calc}
For scalar functions,
\[
 A_\ell(fg)\le\sum_{a=0}^\ell A_a(f)A_{\ell-a}(g).
\]
If $\phi$ is analytic on a neighborhood of a compact real interval containing the range of $f$, then for some $C,\delta>0$ depending only on the interval and $\phi$,
\[
           N_u(\phi\circ f)\le C N_u(f)
           \quad\text{whenever }N_u(f)\le\delta .
\]
Averaging with a fixed finite probability law preserves any uniform bound on $N_u$ of the integrands.
\end{lemma}
\begin{proof}
For a fixed choice of $a$ derivative positions on $f$, the array of products of suprema factors as a tensor up to permutation. Its $\ell_s$ norm is the product of the two norms. Summing over choices and dividing by $\ell!$ gives the first assertion. Choose $C_0,R_0>0$ with $\sup |\phi^{(k)}|/k!\le C_0 R_0^{-k}$ on the interval. At each base point, expand in the increment of $f$, which has zero constant term. Multiplication of the positive-order derivative arrays by the first assertion, or the product rule on the jets at that point, gives
\[
 N_u(\phi\circ f)\le
 \sum_{k\ge1} C_0 R_0^{-k} N_u(f)^k .
\]
The pointwise jet argument permits taking each entry's supremum separately since the bound on the scalar derivative is uniform and the arrays on the right already contain entrywise suprema. Take $\delta=R_0/2$. For an average use the triangle inequality at each order.
\end{proof}

\begin{lemma}[Common tests]\label{l:common}
For empirical $\lambda$, all integrands of \eqref{eq:heads} and \eqref{eq:tangent} as functions of $y$ at fixed $x$, and the final value and tangent integrands as functions of $x$, belong coordinatewise to $\HH(M,\rho)$ with constants uniform over the class of Theorem~\ref{t:all}.
\end{lemma}
\begin{proof}
Write $E_j=\max\{N_u(z_j),N_u(w_j)\}$. Initially $E_0\le B_* u$. We claim there exist $C_*$ and $\delta_*>0$ independent of $u,j$ such that
\begin{equation}\label{eq:gron}
             E_{j+1}\le (1+C_*h_j)E_j\quad
             \text{if } E_j\le\delta_*.
\end{equation}
To verify this first differentiate spatially in $x$, holding $y$ fixed. Score formation costs at most a constant times $E_j$ by the entrywise sum constraint and the real bounds on $z,w$. Products of two fields of bounded real size and positive-order norm at most $c E_j$ have positive-order norm at most $C_* E_j$ when $E_j\le1$, by Lemma~\ref{l:calc}. Linear mixing costs the absolute row sum. The gates $\exp$, reciprocal and $\tanh$ are applied on uniformly bounded real intervals, with the interval for reciprocal separated from zero by $e^{-R_*}$. Lemma~\ref{l:calc} thus bounds the positive-order norm of every pre-update expression, including the tangent terms, by $C_*E_j$ for $E_j$ sufficiently small. The averages over $y$ have fixed weights when taking spatial derivatives. There is a fixed finite number of these scalar operations along any path of one step, so a single $\delta_*$ suffices. The identity term in each residual update has coefficient one, giving \eqref{eq:gron}.

Choose $0<\rho\le1$ with $B_*\rho\exp(C_*T)\le\delta_*$ and set $u=\rho$. Induction gives the bound at all steps. Now fix $x$ and regard the integrands as functions of $y$. The same score, product and exponential estimates apply with the other argument fixed. The final integrands $a^\T z$ and $\dot a^\T z+a^\T w$ are bounded linear combinations. The common real bounds and $N_\rho$ bounds imply the asserted $A_\ell$ estimates.
\end{proof}

\subsection{Changing the law in every layer}

\begin{proof}[Proof of Theorem~\ref{t:all}]
Take the class of Lemma~\ref{l:common} and use Theorem~\ref{t:analytic} with a tolerance $\tau$ to be fixed. Compare the two networks with exactly the same parameters, step sizes and tangent direction, one on $\mu$ and one on $\nu$. Define
\[
 d_j=\max\{\nm{z_j^\mu-z_j^\nu}_\infty,\nm{w_j^\mu-w_j^\nu}_\infty\}.
\]
We compare fields at all $x\in X$, regardless of which points occur in each data set. Initially $d_0=0$. For any scalar integrand $f$ used at step $j$, insert the intermediate quantity obtained by integrating the original fields against the substitute law. This gives
\[
 \left|\int f^\mu\,\ud\mu-\int f^\nu\,\ud\nu\right|
 \le \left|\int f^\mu\,\ud(\mu-\nu)\right|
       +\int |f^\mu-f^\nu|\,\ud\nu
 \le\tau+C_*d_j .
\]
The first term uses the uniform analytic test guarantee, even though the function depends on $\mu$. The second follows from the bounded fields, the row and score norms and the Lipschitz constants of scalar gates on the real ranges already proved. Division is Lipschitz there since both denominators are at least $e^{-R_*}$. Consequently
\[
       d_{j+1}\le (1+C_*h_j)d_j+C_*h_j\tau,\qquad
       d_L\le (e^{C_*T}-1)\tau .
\]
Applying the same insertion at the final read gives both errors at most $C_*\tau$. Take $\tau$ a sufficiently small fixed multiple of $\eps$. The same pair of laws works for all directions and for every subsequently selected network.
\end{proof}

\subsection{Quantifying the duration cost by changing the averaging law}

For the original $\tanh$ model one can take the multiplicative
constant in \eqref{eq:bits} at most
\[\exp(\exp(\operatorname{poly}_{r,s}(1+B_*+T))).\]
Here and below polynomial bounds can change by a fixed power at
successive displays. The estimate concerns the common positive
substitute. It gives no machine-precision guarantee for the
signed decoder in Section~\ref{s:direct}.

\smallhead{Real tangent and normalization.}
Write $P_0$ for a sufficiently large polynomial in $1+B_*+T$,
and $\pi_x$ for the probability law proportional to
$e^{S(x,y)}\ud\lambda(y)$. With $F=Dz$,
\[
 H=\E_{\pi_x} F,\qquad
 \dot H=\E_{\pi_x}\dot F+\Cov_{\pi_x}(F,\dot S).
\]
The identity follows by differentiation of a finite quotient.
Since $\nm F_\infty\le B_*Q$ and
$\nm{\dot S}_\infty\le Q^2+2B_*Q\nm w_\infty$,
it gives the earlier real tangent recurrence with coefficient
at most $P_0$. Scale every tangent, including all parameter
directions, by $1/W$ where $W=3e^{P_0T}$.
The rescaled tangent fields then have norm at most one.
The update for these fields uses the rescaled tangent equation
by linearity.

\smallhead{Spatial derivatives.}
Let $E=\max(N_u(z),N_u(w/W))$.
For increments in $x$ about any point $x_0$, put
$\Delta S=S(x,y)-S(x_0,y)$. Bound its positive-degree
Taylor coefficients by one nonnegative array independent of
$x_0,y$. For each ordered derivative word $I$ use
\[
 \frac{Q}{|I|!}\sum_{a,b}|P_{ab}|\sup_x|\partial_I z_a(x)|.
\]
The sum of its weighted order norms is at most $B_*Q E$.
The same construction with three terms works for
$\Delta(\dot S/W)$ at cost $P_0 E$. This common array is needed
because the tilted probability depends on $x_0$ and each
derivative can take its supremum at a different point.

For any component of $F$, rewrite the response near $x_0$ as
\[
       \frac{\E_{\pi_{x_0}}[F e^{\Delta S}]}
            {1+\E_{\pi_{x_0}}[e^{\Delta S}-1]} .
\]
The product majorants of Lemma~\ref{l:calc} bound the
denominator increment by $e^{B_*QE}-1$, below $1/2$ when
$E\le 1/P_0$ for a sufficiently large polynomial. The geometric
inverse then has positive-order norm at most twice this bound.
The numerator has polynomially bounded constant term and
positive-order norm at most $P_0 E$. This applies also to
$\dot F/W$, $\dot S/W$ and $F\dot S/W$ as integrands, using
the preceding common arrays. The covariance formula therefore
bounds the spatial norms of both responses by $P_0 E$.
For $\tanh$ and its derivative the scalar analytic bounds are
absolute on the real line, since both are bounded in the
complex strip $|\operatorname{Im} z|\le1/2$. The remaining
mixing and products give \eqref{eq:gron} for the scaled fields
with polynomial coefficient and inverse-polynomial threshold.
Here one may enlarge the polynomial for the threshold after
bounding the real fields. Thus $\rho^{-1}\le e^{P_0}$ after
adjusting the polynomial. In the integration variable $y$,
the unnormalized exponential costs at most $e^{B_*Q^2}$
times a bounded jet factor. Undoing the tangent scaling gives
$M\le e^{P_0}$.

\smallhead{Transmission through the layers.}
Compare the original and substitute networks in the maximum
norm of the primal and scaled tangent fields. First change
the law at fixed original fields. The raw integrals in
\eqref{eq:heads} and \eqref{eq:tangent} change by at most
$\tau$ apiece. Their ratios and products therefore cost at
most $e^{P_0}\tau$, using the real denominator bound.
Next change the fields at fixed law. Interpolate linearly
between the two bounded pairs of fields. Differentiation in
the interpolation variable $v$ gives
\[
 \partial_v\E_\pi G=\E_\pi\partial_vG+
                \Cov_\pi(G,\partial_v S).
\]
For the four integrands above, real sizes are polynomial
and derivatives are at most a polynomial times the field
distance. This also holds after mixing and the local gates.
Consequently the scaled error obeys
$d_{j+1}\le(1+P_0h_j)d_j+e^{P_0}h_j\tau$.
The larger exponential multiplies only the forcing term.
Iteration and undoing $W$ allow $\eps/\tau\le e^{P_0}$.

Finally choose the largest admissible anchor grid and the
smallest admissible normalizing power of two. Then
$\eta^{-r},P\le e^{P_0}$ and
$\log(C_0+C_1+H)\le e^{P_0}$ by the coefficient and orbit
bounds. Keeping the $P$ names, grid bits and degree capacities
in the accounting of Theorem~\ref{t:analytic} gives the
stated double exponential bound. A large constant in an
intermediate proof is not a lower bound on memory.
\section{What can be learned from the substitute?}

\begin{corollary}[Empirical risk and first derivatives]\label{c:risk}
Suppose a designated input coordinate $x_d$ is a response. Replace the integrand of \eqref{eq:objective} by $(a^\T z_L^\lambda(x)-x_d)^2$. Theorem~\ref{t:all} holds for both objectives on one summary, with changed constants. For any nonempty subclass, a parameter choice within $\gamma$ of the infimum of the substitute risk has empirical excess risk at most $\gamma+2\eps$ on the original data. At a fixed architecture and step schedule, an unconstrained ambient differential of dual norm at most $\gamma$ on the substitute has dual norm at most $\gamma+\eps$ on the original law.
\end{corollary}
\begin{proof}
The coordinate $x_d$ has bounded real size and positive-order norm $\rho$. The new integrand and its first tangent are products and sums of the fields already controlled. Increase $M$ in Lemma~\ref{l:common} and repeat the two-law comparison. The infimum claim follows by two applications of uniform error. The differential claim is the triangle inequality in the dual of the parameter norm.
\end{proof}

To prevent the predictor from reading its own label one can require the last column of $A$ to be zero and freeze it. This illustrates model selection after encoding, including a choice of depth based on answers to previous queries. It does not bound the population risk of the resulting choice. A small uniform gradient discrepancy also need not force two nonconvex optimization paths to select the same solution.

\subsection{Euclidean inputs under a public shape constraint}

Suppose $x=U\diag(\sigma_i)v$ for a known orthogonal $U$,
$\nm v_2\le1$ and $0\le\sigma_i\le C i^{-\gamma}$.
Allow initial rows and perturbations bounded in $\ell_2$.
For any $0<a\le1/2$ with $a<\gamma$ the positive substitute
bound holds with exponent $1/a$. Indeed choose the minimum-norm
preimage $v$ and apply Theorem~\ref{t:all} on that variable with
$r=2$, $1/s=1/2+a$. By H\"older every transformed row satisfies
\[
 \nm{A_{j,:}U\diag(\sigma)}_s
 \le \nm{A_{j,:}}_2\nm\sigma_{1/a}.
\]
The last factor is bounded independently of $d$, also for
the directional calculation. Increase the fixed budget and
rescale the tolerance by that constant. Map the substitute
back by the same public transformation. A Schatten norm bound
on an unknown later projection alone cannot suffice. Even one
arbitrary unit row has every Schatten norm one and already
gives the Euclidean obstruction. For a fixed finite list of
linear probes, a Johnson--Lindenstrauss projection of a fixed
mean and those probes to $O(\eps^{-2}\log(2N))$ dimensions
instead controls their inner products by polarization
\cite{jl}. Such a guarantee for $N$ prespecified probes
does not cover adaptive choice from the entire ball.

\subsection{Architectural variations at fixed budgets}

\smallhead{Bilinear scores.}
For the fixed-budget positive substitute, the score constraint
may be relaxed to
$\sup_{\nm v_\infty,\nm w_\infty\le1}|v^\T P w|\le B_*$
with the same replacement in the direction norm.
For a fixed argument the coefficient vector in the other
argument then has $\ell_1$ norm at most $B_*Q$.
The transpose has the same bound. This suffices for both
single-variable uses in Lemma~\ref{l:common} and for the
field comparison. Use the original quotient proof here.
A Hadamard matrix of order $m=2^k$ divided by $m^{3/2}$
has this norm at most one by Cauchy--Schwarz, while its
absolute entry sum is $\sqrt m$. An operator norm bound
alone allows the identity, with score $m$ on two all-ones
fields, so it cannot give the same range estimate.

\smallhead{Normalization and activations.}
In the nonidentity branch replace $z$ throughout by
$z/(\delta+m^{-1}\sum_i z_i^2)^{1/2}$, for fixed $\delta>0$,
or first subtract the coordinate mean for layer normalization.
One may use a bounded gain and bias with bounded perturbations.
Keep the identity branch unchanged. One may also replace
$\tanh$ by GELU, SiLU or softplus. These functions are real
analytic on every compact real interval and have at most
linear growth. The normalized field has size at most
$C_\delta(1+\nm z_\infty)$, including centering. Convexity of
attention averaging and the row bounds therefore give
$1+\nm{z^+}_\infty\le(1+C h_j)(1+\nm z_\infty)$.
This supplies a uniform real compact range at fixed duration.
Averages of squares, centering, the inverse square root on
$[\delta,\delta+C]$ and their first differentials obey
Lemma~\ref{l:calc} by finite compositions and row sums.
The real tangent recurrence, spatial induction and law
comparison consequently give the same fixed-parameter rate.
These extensions concern Theorem~\ref{t:all}. They need
separate numerical analysis for the direct evaluator.

\smallhead{Positions.}
With fixed positional vectors appended at encoding, assume
the joint input lies in the same unit ball, after public
rescaling if necessary. Replace $d$ by the joint dimension.
This covers bidirectional interactions on a multiset of
token-position pairs. The substitute law need not retain
each original position. New positional assignments after
encoding and causal masks are outside this corollary.
\section{Evaluating a network directly on the message}\label{s:direct}

The substitute law gives a single interpretation of the message as data. Recovering that interpretation is expensive. We now give a different decoder for evaluation and differentiation. It uses exactly the same kind of message and never searches for data. This additional guarantee requires fixing the tolerance and radius in the encoder for both uses.

\begin{theorem}[Direct evaluation]\label{t:direct}
In Theorem~\ref{t:all} one can choose the summary so that the following also holds. There is a scalar objective $\widehat J$ computable directly from the retained state, with
\[
       |J_\mu-\widehat J|\le\eps,\qquad
       \sup_{\nm{\xi}_*\le1}
       |\ud J_\mu[\xi]-\ud\widehat J[\xi]|\le\eps
\]
simultaneously for the same class, including the squared loss of Corollary~\ref{c:risk}. The estimates are derivatives of the actual computed objective. This objective need not coincide with $J_\nu$.

At fixed budgets and exponents, the number of arithmetic operations for a value and directional derivative is polynomial in $1/\eps$, the width, the number of steps, $\log(2d)$ and $\log(2t)$, given random access to parameters. A leaf can be processed in polynomial time in $d,1/\eps$ and a merge in polynomial time in $1/\eps,\log(2d),\log(2t)$. Computing a full dense gradient can additionally cost a polynomial in $d$ to accommodate its size.
\end{theorem}

Here we count exact real arithmetic, comparisons, elementary exponentials and initial grid rounding, with the public model constants and precision tables fixed. The theorem bounds neither floating point conditioning nor the bit complexity of transcendental arithmetic. The stored representation remains a genuine finite bit string.

\subsection{A signed rule inside a nonlinear computation}

Write $\mathcal Q$ for the scalar linear functional defined by the retained dictionaries, before searching for a compatible history. Explicitly, if $c_\ell$ are the signed sums after compression,
\[
                 \mathcal Q f=\sum_{\ell\ {\rm retained}}
                       \ang{V_\ell(f),c_\ell/t}.
\]
By construction $\mathcal Q$ is a finite linear combination of partial derivatives at real anchors. It need not be integration against a positive measure. In \eqref{eq:heads}--\eqref{eq:objective}, replace every integral by $\mathcal Q$ in its integration variable, keeping the dependence on the query variable intact. Do the same in \eqref{eq:tangent}. Division makes this a potentially unstable operation. In particular, the positivity argument used with a compatible probability law no longer applies directly.

Let $\nm f_\rho=A_0(f)+N_\rho(f)$. For any desired $0<\delta\le1/2$, encode for $\HH(1,\rho)$ with tolerance $\delta$. The proof of Theorem~\ref{t:analytic} and homogeneity give
\begin{equation}\label{eq:scalarQ}
             |(\mathcal Q-\mu)f|\le\delta\nm f_\rho .
\end{equation}
Here a measure also denotes its integration functional. Increasing the constant precision by any fixed factor does not change \eqref{eq:bits}.

For a function of two points, define
\[
 A_{ab}(f)=\frac{\left\|\left(\sup_{x,y\in X}
   |\partial_x^I\partial_y^J f(x,y)|\right)_{|I|=a,\,|J|=b}\right\|_s}{a!\,b!},
 \quad
 \nm f_{\rho,\rho}=\sum_{a,b\ge0}\rho^{a+b}A_{ab}(f).
\]
Both index lists are ordered. Denote the sum restricted to $a>0$ by $N^x_{\rho,\rho}$. The sum restricted to $a+b>0$ is $N^+_{\rho,\rho}$.

\begin{lemma}[Integrating one variable]\label{l:operator}
For smooth functions with finite displayed norm,
\[
 \nm{(\mathcal Q-\mu)_y f}_\rho\le\delta\nm f_{\rho,\rho},
 \qquad
 N_\rho(\mathcal Q_y f)\le (1+\delta) N^x_{\rho,\rho}(f).
\]
\end{lemma}
\begin{proof}
The finite derivative rule commutes with $\partial_x^I$. For fixed $x,I$ apply \eqref{eq:scalarQ} to $\partial_x^I f(x,\cdot)/a!$. Take the supremum over $x$ and the $\ell_s$ norm over $I$. Moving the supremum inside the sum and using Minkowski over orders $b$ bounds the result by $\delta\sum_b\rho^b A_{ab}(f)$. Sum over $a$ with weights $\rho^a$. For the second assertion use only $a>0$ and add the ordinary average, whose bound has coefficient one.
\end{proof}

\subsection{Why each normalization is safe}

\begin{proof}[Proof of the error guarantee in Theorem~\ref{t:direct}]
The product and gate estimates of Lemma~\ref{l:calc} hold in the joint norm with $N^+_{\rho,\rho}$ in place of $N_\rho$. To see this, distribute derivative positions independently in the two lists. The two binomial factors cancel against $a!b!$ in exactly the same way, and summing over bidegrees gives the identical scalar majorant. A field depending only on one argument has its original norm when regarded as a two-variable function.

Use hats for the recursion with $\mathcal Q$. The following induction keeps both $\widehat z,\widehat w$ within one in real sup norm of their true fields and keeps their positive-order norms below a sufficiently small constant $e_{\rm max}$. Suppose this holds at the start of a step. All real inputs of the pre-integration expressions are then in a fixed compact range. Let
\[
 e_j=\max\{N_\rho(\widehat z_j),N_\rho(\widehat w_j)\},\qquad
 d_j=\max\{\nm{\widehat z_j-z_j^\mu}_\infty,
                \nm{\widehat w_j-w_j^\mu}_\infty\}.
\]
The approximate integrands in \eqref{eq:heads} and \eqref{eq:tangent}, formed before applying $\mathcal Q$, have bounded real sizes and joint positive-order norms at most $C_*e_j$. Indeed they use only products, bounded linear maps and exponentials on bounded intervals. This step uses the joint estimate including all mixed derivatives.

For the approximate denominator the true average of its approximate integrand is at least $\exp(-B_*(Q+1)^2)$ everywhere. By Lemma~\ref{l:operator} the substitution of $\mathcal Q$ changes it by at most $C_*\delta$. Choose a preliminary upper limit on $\delta$ to keep at least half that lower bound. The remaining gates, including reciprocals and their derivatives, now operate on fixed real ranges. All integrated fields have positive-order norms at most $2C_*e_j$ by Lemma~\ref{l:operator}. The rest of the step obeys the one-variable calculus. Taking $e_{\rm max}$ small enough, we obtain
\[
        e_{j+1}\le(1+C_*h_j)e_j.
\]
For the real perturbation bound, insert the true average of the \emph{approximate} integrand. Lemma~\ref{l:operator} bounds the change of functional by $C_*\delta$, and the Lipschitz bounds control the change of fields inside the true average by $C_* d_j$. Thus
\[
        d_{j+1}\le(1+C_*h_j)d_j+C_*h_j\delta.
\]
All constants were chosen on fixed enlarged real ranges and a small positive-order neighborhood, independently of $\rho$ and of any further decrease in $\delta$. Starting at $d_0=0$ and $e_0\le B_*\rho$, choose $\rho$ so that $B_*\rho e^{C_*T}$ is below the allowed positive-order threshold. Then choose $\delta=c_*\eps$ with $c_*$ small enough that $(e^{C_*T}-1)\delta\le1$ and the denominator condition holds. Induction closes. A final application of \eqref{eq:scalarQ} and the real comparison at the readout gives the required errors after reducing $c_*$ if necessary. The same estimates apply to the polynomial squared loss.

The bound on the value of the denominator is strict. For any fixed finite architecture all operations therefore remain well defined on a parameter neighborhood of the given point. Since $\mathcal Q$ is independent of the parameters and consists of finitely many derivatives, the tangent computation differentiates the direct objective itself. Taking $\rho$ small enough and $c_*$ small enough also guarantees the compatible-law conclusion by the earlier proof, since the norms of the true integrands at that radius are bounded uniformly.
\end{proof}

\subsection{Which coefficients must actually be evaluated?}

\begin{proof}[Proof of the arithmetic bounds in Theorem~\ref{t:direct}]
Absent levels cost nothing. For the other levels $\ell\le C+\log_2(1/\eps)$ and $J_\ell\le C K 2^{-\ell/\alpha}$ with $K=\eps^{-1/\alpha}$, adjusting fixed constants. Expand a retained coordinate of $\mathcal Q$ using its mixed difference. It asks for at most $2^P$ derivatives at named anchors, of a single multiindex $\beta$ with $|\beta|=\ell$. Coefficients include the known factorial and multiplicity factors. Terms need not be combined.

For each such request $(a,\beta)$, keep the Taylor coefficients at $a$ of every hidden coordinate for all $\gamma\le\beta$ componentwise. This finite array is a truncated jet. Its size is $\prod_i(1+\beta_i)\le2^\ell$. Thus the total number of slots per scalar field, even counting duplicates, is at most
\[
          2^P\sum_{\ell\ {\rm retained}}2^\ell J_\ell
            =O\bigl(K\log(2/\eps)\bigr)
\]
since $\alpha\le1$. A positive-order derivative is the corresponding Taylor coefficient times its multiindex factorial. For each ordered pair of requests, form the rectangular array for the two variables using the separate arrays of the fields. Multiply polynomials, discarding all indices outside the prescribed box. Discarded terms cannot contribute to an index inside the box, by nonnegativity of exponents. Apply analytic gates by expanding around the scalar constant term. Powers of the remaining increment above the total degree of the box vanish within the box. Reciprocal uses a geometric series, exponential uses its factorial coefficients, and $\tanh z$ can be computed as $(e^{2z}-1)/(e^{2z}+1)$.

In each such array extract the requested $y$ derivative and multiply by its coefficient in $\mathcal Q$, retaining every requested $x$ coefficient. Summing over the $y$ requests gives exactly the $x$ arrays for the integrated fields. Divide and perform the local update in those arrays. Repeat until the final read, with the same operations on tangents. The number and size of these arrays, and even naive polynomial multiplication on them, are polynomial in $1/\eps$. The number of steps enters linearly. Initialization reads only the named anchor coordinates and derivative directions of $A$. This explains the logarithmic indexing cost in the ambient dimension when random access is available. Taking coordinate directions in turn suffices for a full gradient.

\smallhead{Encoding without enumerating $d^\ell$ entries.}
For a sorted word $I$ define its score $p(I)=m_I^{1/s'}|y_I|$. At any given length $\sum_I p(I)^r\le1$ because $r/s'\le1$. A nonzero stored leaf entry requires $p(I)\ge H\omega^\ell h_\ell/2$ by the choice of $w_I$. For any prefix $I_1$ and remaining suffix $I_2$,
\[
 m_I\le 2^\ell m_{I_1}m_{I_2},\qquad
 p(I)\le2^\ell p(I_1)p(I_2)\le 2^\ell p(I_1).
\]
The multiplicity bound follows by interleaving positions. Hence it suffices to expand prefixes with $p(I_1)\ge 2^{-\ell-1}H\omega^\ell h_\ell$, or use the dyadic upper estimate $w_{I_1}|y_{I_1}|$ in this test. At any length the sum-of-powers bound limits the retained prefix count to a polynomial in $1/\eps$, since the threshold is inverse polynomial and the dyadic estimate loses at most a factor of two. Extend each prefix at most $d$ ways and duplicate only the bounded number of anchor subsets. The powers of two determining $w_I$ can be tabulated by the multiplicity partitions of orders at most $\ell$, of which there are at most $2^\ell$ per positive order. The dictionary merge uses the previously bounded number of slots and counter bits. This proves the remaining assertions.
\end{proof}

The procedure still has potentially prohibitive polynomial costs. Its significance is that the data need never be reconstructed or even enumerated at query time. The algebra resembles local expansions in fast transforms and Taylor-mode automatic differentiation \cite{fmm,jet}. The stability argument above is necessary because a signed derivative rule is applied at every change of the hidden data distribution.

\subsection{A conservative precision bound}

\begin{corollary}[Numerical readout]\label{c:numerical}
Fix the budgets and exponents and supply the public dyadic tables from the construction. For rational network parameters, steps and a rational direction of norm at most one, the direct value and directional derivative can be approximated to additional error $\zeta$ in bit time polynomial in the arithmetic cost bound above, the maximum supplied scalar bit length, the precision-table bit length and $\log(2/\zeta)$. We assume indexed access to individual input scalars. This is a worst-case simulation bound. It does not assert stability at a fixed machine precision.
\end{corollary}
\begin{proof}
The evaluation schedule of the decoder after reading the dictionaries is independent of intermediate real values. Use ordinary Taylor coefficients. For a word with multiplicity multiindex $\beta$, its term in $\mathcal Q f$ is precisely
\[
 \frac{c_{\ell,E,I}}{t}\frac{H\omega^\ell}{w_I}
  \sum_{F\subseteq E}(-1)^{|E|-|F|}\,[v^\beta]f(a_F+v).
\]
Indeed $m_I/\ell!=1/\beta!$, already included in the Taylor coefficient. These rational scalings have polynomial bit lengths. The conversion need never form a factorial of order greater than the largest retained degree $l=O(1+\log(1/\eps))$.

Here are uniform bounds on the exact circuit. By the proof of Theorem~\ref{t:direct}, analytic fields and the integrated and pre-integration expressions have bounded one- or two-variable norms at the fixed radius $\rho$. Each stored Taylor coefficient of bidegree at most $(l,l)$ is therefore bounded in magnitude by $C_*(2l)!\rho^{-2l}$, using the ordered derivative bounds and dropping the multiindex divisors. When evaluating a gate, its increment powers need at most $2l$ factors. An array has at most $2^{2l}$ entries. Even expanding a power without cancellation bounds its intermediate sums by products of at most $2l$ coefficient bounds and array sizes. The zero-order reciprocal divisors are bounded below by positive constants by the proof, and the scalar exponential arguments are in fixed compact ranges. Compute reciprocal coefficients by powers of the normalized increment, and implement $\tanh$ via the exponential and reciprocal. Sums over coordinates or requests add at most their number of terms as a factor. These bounds apply afresh at each layer, including the tangent expressions.

Consequently there is a bound $2^b$ on all intermediate magnitudes and reciprocal divisor magnitudes, with $b$ polynomial in $l$, the logarithms of the array and circuit sizes, $\log(2t)$ and the supplied bit lengths. Here a reciprocal divisor magnitude means the magnitude of the inverse of a nonzero divisor. Include one extra unit of slack on the compact scalar exponential ranges. In a neighborhood of size $2^{-b-2}$ of the exact operands each binary arithmetic gate and each scalar exponential has Lipschitz constant at most $2^{C(b+1)}$ for an enlarged fixed $C$. If the circuit has $S$ gates, using
\[
            O\bigl((S+1)(b+1)+\log(2/\zeta)\bigr)
\]
fractional bits with a sufficiently large constant controls accumulated absolute error by $\min(\zeta,2^{-b-2})$. This follows by induction on the maximum previous error, multiplying by the Lipschitz bound and adding one rounding allowance at each operation. On a fixed real interval an exponential at a dyadic argument can be evaluated to this precision in polynomial bit time by its scalar series with a factorial remainder bound, using exact rational partial sums and final rounding. Basic arithmetic and initial conversion have the same polynomial bound. This proves the claim.
\end{proof}

One may allocate half the final error to numerical evaluation. Coordinatewise repeated evaluation to accuracy $\zeta$ divided by the number of scalar parameters suffices for dual-norm gradient error $\zeta$, since every admissible perturbation has entries of magnitude at most one. Only the exact surrogate is asserted to have the exact differential in Theorem~\ref{t:direct}.

\section{What forces more information?}

\begin{proof}[Proof of Theorem~\ref{t:no}]
With width one and no update, repeat a single observation $x$ exactly $t$ times. The allowed outputs include $\ang{u,x}$ for every $\nm u_s\le1$. Hence two possible points at distance greater than $2\eps$ in $\ell_{s'}$ cannot share a successful message.

For $\alpha>0$ write $K=\eps^{-1/\alpha}$ and let $k=\lfloor cK\rfloor$ for sufficiently small fixed $c>0$. Greedily choose $k$-subsets of $[d]$ at symmetric differences greater than $k$. Each choice removes at most
$\sum_{j\le k/2}\binom kj\binom{d-k}j\le2^k(2ed/k)^{k/2}$ sets from a total of at least $(d/k)^k$. For sufficiently small $\eps$ and $d\ge K^2$ the logarithm of the resulting family size is $\Omega(K\log d)$. Assign $k^{-1/r}$ to the coordinates of each chosen set and zero elsewhere. Pair distances are at least $k^{-\alpha}>2\eps$.

For $\alpha\le0$ use sign vectors of amplitude $d^{-1/s'}$. They belong to $X$ since $1/r\le1/s'$. A binary code at distance at least $d/4$ has size exponential in $d$ by greedy deletion of Hamming balls. The corresponding $\ell_{s'}$ distances are at least $2(1/4)^{1/s'}$, with the usual endpoint convention.

Finally take $\alpha>0$ and all $2^d$ sign vectors at amplitude $d^{-1/r}$. For any requested coordinate select it with $A$, set $B=1$ and $C=P=D=0$, set biases to zero, $a=1$ and $h_j=1$. Every layer is now the same scalar update
\[
                         z\longmapsto z+\tanh z .
\]
Until $|z|$ reaches one its magnitude increases by a factor at least $1+\tanh 1$ by concavity on $[0,1]$ and oddness. The sign is preserved thereafter. At most $\lceil(\log d)/(r\log(1+\tanh 1))\rceil$ steps therefore suffice to read any desired sign with constant margin. This proves the time obstruction even without attention.

For randomized schemes fix a random tape successful simultaneously on the requisite queries for at least two thirds of the uniform packing. A message can represent at most one successful packing element. Counting messages proves all three claims.
\end{proof}

The obstruction depends on the ability to select the measured coordinate after encoding. A single prescribed functional at a prescribed model can be communicated just by its output. The logarithmic-time example uses a local amplifying update. It does not assert a sharp threshold in $T$ for arbitrary attention networks.

\subsection{Exponential memory at fixed input dimension}

Even in dimension one, at a fixed small tolerance and $B_*=1$,
some histories require $\exp(\Omega(T))$ bits for values alone
as $T$ grows. We allow the width and history length to grow.
No attention or parameter differential is needed.

Take even $n$ and the $n$ midpoints $x_i=(2i-1)/n-1$ in
$[-1,1]$. We first show how to prescribe arbitrary signs
$\sigma_i$ there using $O(\log n)$ unit residual steps.
For every interior boundary $t_j=2j/n-1$ initialize one
coordinate at $x-t_j$. Keep additional coordinates at zero.
Use the update $f(z)=z+\tanh z$ separately on each boundary
coordinate. Every initial magnitude on the grid is at least
$1/n$. By the preceding growth estimate it takes $O(\log n)$
steps to reach magnitude one, after which each step adds at
least $\tanh1$ in magnitude. In another $O(\log n)$ steps
all magnitudes reach $\log(16n)$. Use a fresh zero coordinate
per boundary and one step to write $s_j(x)=\tanh(z_j(x))$.
Its error against $\sign(x-t_j)$ is at most $2/(16n)^2$.

For exact boundary signs the expression
\[
   \frac{\sigma_1+\sigma_n}{2}+
     \sum_{j=1}^{n-1}\frac{\sigma_{j+1}-\sigma_j}{2}s_j(x_i)
\]
equals $\sigma_i$ by telescoping. The actual error is below
$1/4$. Divide the entire affine expression by $n$ and write
its hyperbolic tangent into another fresh coordinate.
The row sum and bias bounds hold, and the resulting signed
magnitude is at least $1/(2n)$ by monotonicity and concavity
on $[0,1]$. Amplify again by $f$ for $O(\log n)$ steps to
reach magnitude three and apply a final hyperbolic tangent
into a fresh readout coordinate. The result has the requested
sign and magnitude above $.99$. Unused rows of each mixing
matrix are zero, so previously stored values are unchanged.
All initial biases are admissible and each update uses
$C=P=D=0$.

Choose one point from each of $n/2$ disjoint pairs of grid
points. A binary code differing on at least $n/8$ pairs
has $\exp(\Omega(n))$ such histories. For two codewords
assign opposite prescribed signs on their exclusive points.
Common points cancel. The empirical means differ by at least
$2(.99)(n/8)/(n/2)>.49$. The simultaneous-success counting
argument now gives $\Omega(n)$ bits. Choosing even $n$
exponential in $T$ with a sufficiently small exponent proves
the claim. This is a width-$O(n)$ value construction.
A related width-one derivative obstruction appears in
\cite{stablecomp}. The double exponential upper bound still
leaves a gap in duration.
\section{A severe finite test of the moment argument}

Theorem~\ref{t:analytic} allows a very fine anchoring grid. Does matching just a few local moments at a convenient grid suffice? We construct two data sets with identical exact low-order statistics. Testing them against random networks alone gives an overly favorable answer.

\smallhead{Equal moments by construction.}
Use $r=s=1$, $d=4$, $B_*=T=2$. For $k=1,\ldots,12$ and each sign $\sigma$, include $\binom kj$ copies of each point
\[
       x=\left(\frac{u}{4},\frac{v}{4},
                \frac{2j-k}{g},\frac{8\sigma uv(-1)^j}{g}\right),
 \qquad u,v\in\{-1,1\},\quad 0\le j\le k .
\]
Initially $g=64$ and the coarse step is $1/4$. Each law has $4\cdot2^k$ observations. The anchors are exactly the first two coordinates. The laws have disjoint supports. For each anchor subset the residual moments through total degree $k$ agree. Indeed an even power of the last coordinate removes $\sigma$. An odd power leaves a factor $(-1)^j$ multiplying a polynomial of degree less than $k$ in $j$, whose alternating binomial sum vanishes. At degree $k+1$ the product of the $k$th power of the third coordinate with the fourth coordinate separates the laws when both anchor signs are specified. Exact integer checks confirmed the 4,086 equal symmetric entries tested across the designs.

\smallhead{Identical weights across the pair.}
We tested nine seeded readers of widths one, three and eight, two prescribed interacting scalar readers and a control with $C=0$ at evaluation (with its perturbation still allowed), using $L=2,8,32,128$ equal steps. The differential gap is the dual norm of the difference, permitting separate perturbations at each layer. A second check ties the perturbations. One strong scalar reader uses
\[
 A=(1/2,1/2,1/2,1/2),\quad b=1/8,\quad a=1,\quad
 (B,C,D,P,b_j)=(2,3/4,1,3/4,-1/4).
\]
For $k=12$ the largest absolute value and differential gaps over the nine seeded readers and four schedules were $1.18\cdot10^{-9}$ and $1.94\cdot10^{-6}$ or less. The displayed reader at $L=128$ had gaps $.022704$ and $23.883$. Tying its perturbations left a gap of $23.772$. Two data sets with matching measurements force at least half the observed discrepancy as worst-case error for any deterministic rule using only those measurements. The example concerns exact moments on this coarse grid. It does not show that the rounded counter states of Theorem~\ref{t:analytic} coincide.

\begin{table}[t]
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
&\multicolumn{2}{c}{$k=6$}&\multicolumn{2}{c}{$k=12$}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
$g$ & Value & Differential & Value & Differential\\
\midrule
64    & $.03576$ & $30.42$ & $.02270$ & $23.88$\\
128   & $5.06\cdot10^{-5}$ & $.00259$ & $.000121$ & $.00681$\\
256   & $4.02\cdot10^{-5}$ & $.000764$ & $8.81\cdot10^{-6}$ & $.000350$\\
512   & $1.45\cdot10^{-6}$ & $8.63\cdot10^{-5}$ & $5.34\cdot10^{-9}$ & $2.91\cdot10^{-6}$\\
1024  & $1.66\cdot10^{-7}$ & $1.49\cdot10^{-5}$ & $1.72\cdot10^{-10}$ & $8.49\cdot10^{-8}$\\
\bottomrule
\end{tabular}
\caption{Largest observed gaps across the twelve readers at 128 steps and total time two. The smaller residuals are an exploratory follow-up. Each change of $g$ changes the data. A maximum over tested networks is a lower bound on the uniform discrepancy.}\label{t:stress}
\end{table}

\smallhead{Follow-up.}
Keeping the first two coordinates fixed, we divided the last two by factors of two through sixteen. Taking the corresponding coarse step $16/g$ retains the same anchors. Table~\ref{t:stress} shows the gaps for these smaller residuals. Refining the time discretization at $g=64$ preserves the obstruction. From 128 to 1,024 steps at $k=12$, the value gap falls by about 2\% while the differential gap increases by about 21\%. At $k=12$ and $L=1024$ the gaps remain $.022219$ and $28.898$. The tests use CPU arithmetic, exact integer moment checks and separate high-precision spot checks. They probe the need for scale control and the distinction between typical and uniform queries. They do not measure the size or speed of a deployed encoder.

\subsection{An interval certificate on the smaller residuals}

The last row of Table~\ref{t:stress} could suggest that moments through degree twelve are safe at $g=1024$. We fit a stronger reader to the $k=6$ pair and reused it on the $k=12$ pair. This was an exploratory search, followed by a check using integer interval arithmetic with the reader fixed. The check exhibits a separating function and is independent of the success probability of the search.

\begin{proposition}[A finite obstruction to a coarse prescription]\label{p:example}
Set $k=12$, $g=1024$, and use anchors at spacing $1/64$. Consider any deterministic rule given only the count and all exact anchored moments through degree twelve, including all anchor subsets. For some width-one reader at $B_*=T=2$ with sixteen tied steps, its worst-case absolute value error is greater than $1/400$. Its worst-case absolute error for the initial bias derivative is greater than $1/80$.
\end{proposition}

\begin{proof}[Proof with reproducible integer certificate]
Use the same pair of laws and the following parameters in units of $10^{-6}$. In order they are
\begin{align*}
 A &: (-641125,-46386,717697,550262),\\
 (b,a)&: (-1126713,1958399),\\
 (B,C,D,P,b_j)&: (1958399,1767013,-1767013,-1958399,-1309673).
\end{align*}
The initial row sum is $1.955470$ and the separate scalar bounds are at most two. The steps are $1/8$. Each of the 819 potentially nonzero indexed moments agrees by the finite difference argument. The two differences, first law minus second law, lie in the intervals
\[
 \begin{array}{ll}
 J_+-J_- &\in[0.005284174373655991,\ 0.005284174373655992],\\
 \partial_b J_+-\partial_b J_- &\in[0.026215576050807111,\ 0.026215576050807112].
 \end{array}
\]
Here are details for verifying the enclosures. The accompanying \emph{certificate.py} uses endpoint integers in units of $2^{-256}$. Round both endpoints of every operation outwards. For each exponential evaluate its monotone endpoints by reducing the argument by $2^{10}$, taking 48 Taylor degrees in Horner order and squaring ten times. The code checks $|x|\le64$ before reduction. The remainder before squaring is bounded by $2(1/16)^{49}/49!<2^{-256}$, so one extra unit at either end suffices. Apply \eqref{eq:heads}--\eqref{eq:step} and \eqref{eq:tangent} on the 52 distinct atoms of each law, starting the bias tangent at one, using $\tanh t=(e^{2t}-1)/(e^{2t}+1)$. The code checks every divisor is positive. Halving the two gaps proves the result since the messages coincide. The same bounds apply to worst-case expected absolute error for a randomized decoder of this moment list. For either scalar quantity, couple the two runs using the same random tape. Their estimate $Z$ is identical, and $\mathbb E|Z-u|+\mathbb E|Z-v|\ge |u-v|$ for the two true readings $u,v$. The worse input can depend on which quantity is being measured.
\end{proof}

The same unrounded fitted reader, run with 128 steps at the same total time on the $k=12$ pair, gave a numerical output gap of $.03266$ and a full differential gap of $.3995$. The largest corresponding gaps of the twelve preselected readers at that schedule were below $1.72\cdot10^{-10}$ and $8.50\cdot10^{-8}$. Only the sixteen-step rounded instance above carries the integer certificate.

This obstruction concerns the prescribed moment list. A different summary, including one with finer anchors or higher orders, may separate these laws. It also shows why preserving the answers of a fixed panel of networks is a weak test for post-encoding model selection.

\section{A direct computation without reconstructing rows}

We implemented the derivative-array recursion of Section~\ref{s:direct} for scalar fields on the 128 observations $x_i=(2i+1)/256$, $0\le i<128$. For this experiment we supplied exact local moments through a chosen order $k$ at anchors of spacing $1/H$. In dimension one these are equivalent to the exact subset statistics at each degree. The anchor-zero moments can be recovered by subtracting all named anchors from the unconditioned total. The decoder receives only the moments and anchors. It performs the bivariate multiplication, integration in the second variable, division, activation and final read on the arrays. A complex-step derivative in the initial bias is compared to an explicit tangent on the original empirical distribution. This test isolates the effect of a finite grid and finite degree. It does not include the additional counter rounding of the full encoder.

Two fixed scalar readers have parameters $(A,b,a,B,C,D,P,b_j)$ in that order,
\[
       (1/2,-1/4,1,-1/2,1/2,1,3/4,1/8),\qquad
       (2,2,1,2,-2,1,-2,0).
\]
The second deliberately stresses small normalizers. At $H=1,k=1$ its first denominator at anchor zero is the mean of the linearization of $e^{-8-8y}$ about zero. The result is $-3e^{-8}$. This is an exact failure of the coarse rule even though the true normalizer is positive.

We used total time two with $1,4,16$ equal steps, $H=1,2,4,8,16,32,64$ and $k=0,1,2,4,8,12$. We stopped on a nonpositive denominator and counted it as a failure, as well as any value or derivative error exceeding $.01$. We applied no clipping or fallback. Across 252 settings the outcomes were
\begin{center}
\small
\begin{tabular}{@{}lrrr@{}}
\toprule
Reader and events per 42 settings & One step & Four steps & Sixteen steps\\
\midrule
First, nonpositive denominator & 0 & 0 & 0\\
First, all failures & 7 & 6 & 6\\
Second, nonpositive denominator & 3 & 14 & 20\\
Second, all failures & 25 & 35 & 42\\
\bottomrule
\end{tabular}
\end{center}

For example, at $H=4,k=4$ and sixteen steps the first reader gave value and derivative errors below $2.2\cdot10^{-9}$ and $6.9\cdot10^{-9}$. On the second reader even $H=64$ at this depth gave an absolute derivative error about $.0101$ at degree two and $63.52$ at degree twelve. Raising the degree at a fixed grid can be counterproductive. At $H=1,k=12$ a separate 90-digit recurrence for the second reader confirmed a spurious value below $-2.48\cdot10^7$ and derivative above $1.68\cdot10^{11}$. Thus large errors can persist beyond ordinary double precision. The theorem chooses the local scale before the degree budget, and its sufficient grid need not lie in the experimental range. These are numerical diagnostics of a decoder, with no observed time or storage advantage asserted.

\subsection{A positive computed denominator alone is insufficient}

An exploratory follow-up at $H=128$ and sixteen steps brought both errors of the second reader below $.01$ at all the tested degrees except degree one, where the denominator became nonpositive at step fifteen. Each anchor then represents just one point, forfeiting any reason to expect compression. A further issue can be seen exactly even with one step.

On the same data set use the degree-one rule at $H=1$, so $\mathcal Q f=f(0)+f'(0)/2$. For $0<\delta\le1/2$ take
\[
 (A,b,a,B,C,D,P,b_0^{\rm step})=
 (2,2,1,0,\delta,1,-(1-\delta)/2,-1-2\delta),
 \qquad h_0=2 .
\]
Here $b$ is the initial bias and $b_0^{\rm step}$ is held fixed. Writing $z=b+2x$, direct application of the rule in the second variable gives the denominator and the attention value
\[
   e^{Pzb}(1+Pz),\qquad b+\frac{1}{1+Pz}.
\]
At the only evaluation anchor $x=0,b=2$ the denominator is $\delta e^{4P}>0$ and the argument of $\tanh$ vanishes. Differentiating once in $x$ to perform the final read yields
\[
  \widehat J=2+1/\delta,\qquad
  \partial_b\widehat J=1+2(\delta-P/\delta)+4P^2/\delta^2 .
\]
In the actual empirical computation $1\le J_\mu\le5$. The derivative of the attention value in the initial bias is $1+P\operatorname{Var}_{x}(z(y))$, with variance under the tilted law at query $x$. It lies in $[0,1]$ since the range has length at most two. Thus $1\le\partial_bJ_\mu\le1+2\delta$. Both errors can diverge while the computed denominator at the requested anchor remains positive. This distinguishes the uniform lower bound in Theorem~\ref{t:direct} from a runtime sign test at the anchors alone.

\section{Limitations and open problems}

The construction makes a strong claim about the information in a data set relative to a specified family of later operations. Its hidden constants include the number of subsets of a sparse anchor and an exponential in $\eta^{-r}$. The common analytic radius may be tiny. Even moderate dimensions can be better served by simply retaining the data. The finite tests explain why dropping the scale conditions to obtain smaller constants would be unsafe.

The first algorithmic problem is to obtain useful precision bounds and reduce the cost of evaluating derivative arrays in the direct decoder. A second is to determine whether a positive substitute can be found efficiently from a valid summary. The hardness of a general linear oracle leaves this question open. A fixed floor need not rescue a coarse rule. In Section~10.1 take $B_*=2$, $T=2$ and $\delta=1/16$. The computed denominator is larger than $e^{-72}/2=e^{-R_*}/2$, so floor clipping leaves the value 18 unchanged while the true value is at most five. Finally the exponential lower bound at fixed input dimension and the double exponential upper bound leave substantial uncertainty about duration. For causal order, the companion study \cite{ordered} uses cumulative measurements and bounded positional increments. The unordered law here cannot solve that problem. For example, in width one a uniform causal step $z_i=x_i+\tanh(i^{-1}\sum_{j\le i}x_j)$ gives opposite final means $\pm\tanh(1)/2$ on the two orders of $\{1,-1\}$. Efficient replay under realistic positional mechanisms remains open. Finally, the result provides no privacy guarantee. In a worst case even one coordinate can be recoverable from the permitted family of queries.

\end{document}